\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{An inverse theorem for graph multicoloring}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={An Inverse Theorem for Graph Multicoloring with Several Demands},
  pdfkeywords={multicoloring, integer programming, fractional covering, graph homomorphisms, product dimension}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\usepackage{upquote}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf 1}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\AddToHook{env/thebibliography/before}{\clearpage}
\begin{document}
\title{An Inverse Theorem for Graph Multicoloring\\[2pt] with Several Demands}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Which functions of several integer demands give the minimum number
of colors in a graph multicoloring? For an integer-valued function
vanishing at zero, we prove that realization after adding an
integral linear form is equivalent to finite generation of its
integer epigraph as an additive monoid. Equivalently, the function
is subadditive and its minimum average costs along integer rays
are attained and extend to a rational polyhedral function.
Every translation with sufficiently large coefficients works.
One graph per translation realizes all integer costs and all
corresponding fractional costs at real demands. It embeds as an
induced subgraph of a direct product of three complete graphs.
The proof converts colors into purchases by sampling once per
column of a covering system. We characterize the possible sets of
demands attaining the fractional bound. For two classes we classify
two-factor realizations and determine the fewest factors at minimum
order for maxima of nonnegative integral linear forms. Given epigraph generators,
we also decide realization without translation.
\end{abstract}


\section{An inverse problem for multicoloring}

A graph with red and blue vertices requires $a$ colors at each red
vertex and $b$ at each blue vertex. Adjacent vertices must receive
disjoint sets of colors. Imagine being given the minimum number
of colors for \emph{every} pair $(a,b)$, with no graph attached.
Which tables can occur?

Here is a test case. Consider the function
\[
 F(a,b)=L_1a+L_2b+\max(a,b)+\ind_{\{\min(a,b)\ {\rm odd}\}} .
\]
Can the last term really be the gap between integral and fractional
coloring for one fixed finite graph? The answer is yes for all
sufficiently large integers $L_1,L_2$. In particular, equality at $(1,0)$ and
$(0,1)$ need not imply equality at their sum. We will give a general
criterion that explains this example.

\subsection{Costs and translations}
Write $\N=\{0,1,\ldots\}$, $[s]=\{1,\ldots,s\}$ and fix $n\ge1$.
All graphs are finite and simple. A partition $V_1,\ldots,V_n$
of the vertices has nonempty classes, with no restriction on edges
within a class. For $b\in\N^n$ let $\chi(G;b)$ be the fewest
independent sets, counted with repetition, covering every vertex
in $V_i$ at least $b_i$ times. We call these sets colors. Excess
colors at a vertex may be discarded. For $x\in\R_+^n$, where
$\R_+=[0,\infty)$, let $\chi_f(G;x)$ be the least total weight of
independent sets meeting the demands $x_i$ with nonnegative real
weights. At $n=1$ these give the usual $b$-fold chromatic number
and $x$ times the fractional chromatic number.

More generally, a finite family of tests is partitioned into $n$
nonempty classes. Each available set of tests, called a column,
has a positive integer price. There are finitely many columns,
and every test belongs to at least one. The \emph{incidence cost}
at $b$ is the least price of a multiset of columns passing each
test of class $i$ at least $b_i$ times. This includes the problem
of buying witnesses for repeated tests whenever a witness passes a
specified subset. For a graph the tests are vertices and all
independent sets have unit price.

For $f:\N^n\to\Z$ with $f(0)=0$ define
\[
 \Gamma(f)=\{(b,t)\in\N^n\times\Z:t\ge f(b)\},\qquad
 f_L(b)=f(b)+L\cdot b\quad(L\in\Z^n).
\]
We call $f\mapsto f_L$ a \emph{translation}. It preserves every saving $f(b)+f(c)-f(b+c)$.
Increasing $L_i$ by one in a graph realization just adds a vertex
of class $i$ adjacent to all other vertices.

\begin{theorem}[Inverse multicoloring theorem]\label{thm:main}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Gamma(f)$ is a finitely generated additive monoid.
\item $f$ is subadditive and there is a maximum $\phi$ of finitely
many rational linear forms on $\R_+^n$ such that
\begin{equation}\label{eq:ray}
           \phi(b)=\min_{k\in\Z_{>0}}\frac{f(kb)}k\qquad(b\in\N^n).
\end{equation}
The minimum must be attained.
\item For some integral $L$, $f_L$ is a finite incidence cost.
\item There is an integer $L_0$ such that for every $L\in\Z^n$ with
$L_i\ge L_0$ for all $i$, some graph $G$ with $n$ classes satisfies
$\chi(G;b)=f_L(b)$ for every $b\in\N^n$.
\end{enumerate}
Whenever these conditions hold, $\phi$ is unique. Every graph
realizing $f_L$ also satisfies
\begin{equation}\label{eq:frac}
               \chi_f(G;x)=L\cdot x+\phi(x)\qquad(x\in\R_+^n).
\end{equation}
The graphs in \textup{(iv)} can be chosen as induced subgraphs of
direct products of three complete graphs, with
$\sum_i L_i+O_f(1)$ vertices. Generators in \textup{(i)} suffice
to compute $L_0$ and construct the graphs.
\end{theorem}

Thus the graph may depend on $L$ but is fixed before the demands
are chosen. The size estimate is sharp up to an additive constant
by applying the ordinary chromatic lower bound at the all-ones
vector. In the direct product, vertices are triples and adjacency
means disagreement in all three positions. Even a cost with zero
integrality gap can require the third position. For example,
$\max(a,3b)$ cannot be realized in two positions after any translation
(Theorem~\ref{thm:two}).

\subsection{Relation to prior work and proof outline}
Stahl's multiple coloring framework \cite{stahl,stahl2} identifies
a $b$-fold coloring with a homomorphism to a Kneser graph. Implications
between different multiplicities are studied, for example, in
\cite{hx}. We use a simultaneous version for many demands in
Section~\ref{sec:zero}. Fractional covers and graph homomorphisms
are treated in \cite{su}. The representation by tuples uses the
product dimension of Lov\'asz, Ne\v{s}et\v{r}il and Pultr \cite{lnp}.

For a single demand, attainment of the least average cost and
eventual periodicity of the difference
$\chi(G;b)-b\chi_f(G;1)$ are classical results of Hilton, Rado
and Scott, as reviewed in \cite[Section~2.2]{johnson}. Our inverse
question asks which entire sequences, or multivariate tables,
can be obtained by choosing the graph.

Blair and Jeroslow \cite{bj} characterized value functions of integer
programs with varying right hand side in terms of Gomory functions.
Our starting point is a fixed equality program on the nonnegative
orthant. Section~\ref{sec:arithmetic} recalls its finite generation
properties. The issue here is to realize that program using exactly
the independent sets of a graph, with unit prices and demands repeated
by class. Two steps do the work. Section~\ref{sec:boxes} converts a
priced cover to a graph even in the presence of additional independent
sets. Section~\ref{sec:encode} makes the equality program sparse and
chooses a single penalty valid for all right hand sides.
Sections~\ref{sec:sharp} and~\ref{sec:two} treat equality with the
fractional bound and the restriction to two positions. We also
compute the number of positions needed when the number of vertices
is minimized first.
Section~\ref{sec:zero} tests whether the linear term can be omitted.

\section{From a cost function to exact sums}\label{sec:arithmetic}

We first isolate the algebraic part of the argument. We include
the quantitative version of Gordan's lemma needed for the finite
test in Section~\ref{sec:zero}. For general background see \cite{bg}.

\begin{lemma}\label{lem:cone}
Let $A$ be an integer matrix with $m$ rows and $d$ columns and
let $\Delta$ be the largest absolute square minor, counting the
empty minor as one. The monoid $\{z\in\N^d:Az=0\}$ is generated by
its elements with all coordinates at most $(d-\operatorname{rank}A)\Delta$. These elements
also generate the real nonnegative solution cone over $\R_+$.
\end{lemma}
\begin{proof}
Intersect the cone with $\sum_i z_i=1$. An empty section leaves
only zero. On the support of a vertex the restricted matrix has
nullity one, since otherwise a nonzero kernel vector of sum zero
would permit a small perturbation in both directions. Cofactors
of independent rows give a nonnegative integral vector on each
ray with coordinates at most $\Delta$. Every point of the cone is
a nonnegative combination of at most $d-\operatorname{rank}A$
such vectors, by Carath\'eodory's theorem in the section, whose
dimension is at most $d-\operatorname{rank}A-1$. For an integral point subtract the
integer parts of the coefficients times the corresponding vectors.
The remainder is an integral solution in the stated box.
\end{proof}

\begin{proposition}\label{prop:sums}
Conditions \textup{(i)} and \textup{(ii)} of Theorem~\ref{thm:main}
are equivalent to a presentation
\begin{equation}\label{eq:sums}
 f(b)=\min\{c\cdot u:Au=b,\ u\in\N^r\}
\end{equation}
with nonzero columns of $A$ in $\N^n$ including all unit vectors,
and $c\in\Z^r$. The real relaxation has value $\phi$.
\end{proposition}
\begin{proof}
Use epigraph generators with nonzero demand as priced columns.
Zero-demand generators only add nonnegative cost. To reach a unit
demand, that very column must be present. Conversely the priced
columns together with $(0,1)$ generate the integer epigraph of
\eqref{eq:sums}. Unit columns guarantee feasibility. Every variable
is bounded at fixed demand by a row in which its coefficient is positive. Adding solutions proves subadditivity.

The real dual maximizes $y\cdot x$ over $A^{\mathsf T}y\le c$.
Taking every component of $y$ sufficiently negative is feasible,
since each column is nonnegative and nonzero. The unit columns
exclude lines. Its finitely many rational vertices give the asserted
maximum of linear forms. A rational optimum on an integer demand
can be scaled to an integer solution. This proves \eqref{eq:ray},
since the relaxation also bounds every ratio from below.
Two such functions $\phi$ agree on the rationals by homogeneity,
hence everywhere by continuity.

Conversely assume \textup{(ii)}. The pointed rational polyhedral cone
\[
       C=\{(x,t):x\ge0,\ t\ge\phi(x)\}
\]
contains $\Gamma(f)$. Use $(0,1)$ on its vertical ray. Every other
extreme ray lies on the graph of $\phi$, since strict slack could be
split off vertically. Choose a nonzero integer demand on each such
ray and apply attainment to obtain a positive multiple on the ray
belonging to $\Gamma(f)$. Denote all chosen ray vectors by $w_j$.

Subtracting integer parts as above expresses each element of
$\Gamma(f)$ as $r+\sum_j u_jw_j$, where the integral remainder $r$
ranges over a finite set. It need not belong to $\Gamma(f)$.
For fixed $r$, the vectors $u\ge0$ of integer coefficients giving
points of $\Gamma(f)$ form an upward closed set by subadditivity.
Dickson's lemma gives finitely many minimal vectors. Indeed every
infinite sequence in $\N$ has an infinite nondecreasing subsequence,
and we can pass to such a subsequence successively in each coordinate.
Take the points corresponding to these minimal vectors, for all
remainders, together with the $w_j$. They generate the epigraph.
\end{proof}

\paragraph{A common multiple.}
One integer $K\ge1$ works simultaneously in \eqref{eq:ray} for
\emph{all} integer demands. In \eqref{eq:sums} take the least common
multiple of the absolute nonzero $n$-rowed basis determinants.
For each $b$, an optimal basic solution becomes integral after
multiplication by $K$. In particular $f(Kb)=K\phi(b)$.

\paragraph{Necessity for covers.}
Let $P$ be the zero-one incidence matrix of the tests and $U$
repeat each class demand on its rows. For prices $p$ the epigraph
of the incidence cost is the image under
\[
 (b,z,e,h)\longmapsto (b,p\cdot z+h)
 \quad\text{of the nonnegative integer solutions of}\quad
 Pz=Ub+e .
\]
Here $h$ is a free nonnegative integer. Lemma~\ref{lem:cone}
gives finite generation. Subtracting $L\cdot b$ from the cost is
an integral shear, proving \textup{(iii)}$\Rightarrow$\textup{(i)}.
Taking all independent sets proves \textup{(iv)}$\Rightarrow$\textup{(iii)}.
For any graph giving the integer costs, clear denominators of an
optimal fractional coloring at each integer demand. This yields
$\chi_f(G;b)=\min_{k\in\Z_{>0}}\chi(G;kb)/k$ and hence \eqref{eq:frac} at
integer demands. Homogeneity extends this to rational demands.
Adding singleton colors in either direction bounds the absolute
cost difference at $x,x'$ by $\sum_i |V_i||x_i-x'_i|$.
Continuity gives \eqref{eq:frac} on the whole orthant.

\begin{corollary}\label{cor:gomory}
Suppose a function on $\N^n$ is integer-valued and obtained from
rational linear forms by finitely many maxima, sums, nonnegative
rational multiples and ceilings. It satisfies \textup{(ii)} with
$\phi$ given by deleting all ceiling operations.
\end{corollary}
\begin{proof}
Each operation preserves subadditivity. The expression without
ceilings is a maximum of finitely many rational linear forms and
bounds the original expression from below. Take a common denominator
of all forms arising at all nodes of the expression without ceilings.
At demands divisible by this denominator every intermediate value
is integral, so no ceiling changes a value.
\end{proof}

\section{From priced sets to unit colors}\label{sec:boxes}

Let $S_1,\ldots,S_r$ be nonempty sets covering $[m]$.
For item $i$ write $J_i=\{j:i\in S_j\}$. Assign each column $j$
a position $\sigma(j)\in[q]$, where $q\ge2$, so that
$\sigma$ is injective on each $J_i$. One can always give each
column its own position. Our application uses $q=3$.

For integer prices $d_j>0$ let
\[
 C_d(b)=\min\left\{\sum_j d_jt_j:
      t\in\N^r,\quad\sum_{j\in J_i}t_j\ge b_i\quad(i\in[m])\right\}
\]
and let $C_d^*(x)$ be the relaxation to nonnegative real purchases
and real demands. Define a graph $G$ on the disjoint union of
\begin{equation}\label{eq:box}
        V_i=\{i\}\times\prod_{j\in J_i}[d_j].
\end{equation}
Distinct vertices $(i,u),(i',v)$ are adjacent precisely when
$u_j\ne v_j$ for every $j\in J_i\cap J_{i'}$. This rule also
applies when $i=i'$. Each \emph{star}
$F_{j,a}=\{(i,x): j\in J_i,\ x_j=a\}$ is independent. One purchase
of $S_j$ pays for all $d_j$ stars at $j$ and covers exactly the
items in $S_j$ once. This proves the upper bounds below.

\begin{theorem}[Simultaneous realization of priced covers]\label{thm:boxes}
Write $D=\min_j d_j$. If $D>q(q-1)$, or if $q=3$ and $D\ge3$, then
\begin{equation}\label{eq:cost}
   \chi(G;b)=C_d(b)\quad(b\in\N^m),\qquad
   \chi_f(G;x)=C_d^*(x)\quad(x\in\R_+^m).
\end{equation}
In both models every optimal coloring can be enlarged at the same
cost to stars of an optimal purchase vector, with all stars of
each column receiving equal weight. For $q=3$ the fractional
identity alone holds whenever $D\ge2$.
\end{theorem}

The difficulty is that a graph allows colors outside the stars.
We use one random choice of values for the entire graph. This will
convert any coloring into purchases meeting all demands, without
increasing the expected cost. We first identify which independent
sets need special treatment.

\subsection{Intersecting partial assignments}

Call a column-value pair $(j,a)$ a \emph{symbol}, of position
$\sigma(j)$. A vertex of $V_i$ carries one symbol for each column
in $J_i$. Independence means that these sets of symbols are
pairwise intersecting. We call a nonempty color \emph{exceptional}
if it is contained in no star. For related extremal results on
fixed multipartite families see \cite{ksv}. The three-position
description below is the matching-number-one case of the structure
in \cite{hns}. We give the short argument for partial assignments.

\begin{lemma}\label{lem:pairs}
For an exceptional color there is a list of at most $q(q-1)$
pairs of symbols in distinct positions such that every vertex of
the color contains a listed pair.
For $q=3$ one of the following descriptions applies.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are three symbols in distinct positions such that
every vertex contains at least two of them.
\item Up to a permutation of positions, the symbol sets are among
the four triples
\begin{equation}\label{eq:fano}
          (x,a,b),\quad(x,c,d),\quad(y,a,d),\quad(y,c,b),
\end{equation}
where the two symbols in each position are distinct.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a vertex $v$ of the color. For each symbol $s$ of $v$ choose
a vertex of the color lacking $s$. Any member carrying $s$ must
meet this chosen vertex at another position. Record the pairs of
$s$ with the at most $q-1$ symbols there in other positions.
Every member meets $v$, which proves the first assertion.

For three positions, pad missing positions with symbols private
to each vertex. Some two triples agree in just one position.
Otherwise, two distinct triples agree in two positions and every
triple agreeing at least twice with both must share those two
symbols. Identical triples alone also have a common symbol.
Both possibilities contradict exceptionality, since a private
symbol cannot be shared by distinct vertices.

Write the chosen triples as $(x,a,b),(x,c,d)$, with $a\ne c$
and $b\ne d$. A triple without $x$ must end in $(a,d)$ or
$(c,b)$. At least one type occurs. If only $(a,d)$ occurs, every
triple with $x$ must contain $a$ or $d$, giving (a) with $x,a,d$.
The other single type is symmetric. If both types occur, all triples
without $x$ must have the same first symbol $y$ to intersect across
types. Meeting both types forces a triple with $x$ to be one of
the original two. This gives (b). Each symbol used in these
descriptions occurs at least twice and therefore is genuine.
\end{proof}

\subsection{One sample for all items}

\begin{proof}[Proof of Theorem~\ref{thm:boxes}]
Discard empty colors and enlarge each nonexceptional color to a
star containing it. Sample $A_j$ independently and uniformly from
$[d_j]$ for each column $j$. This selects one vertex
$(i,(A_j)_{j\in J_i})$ in every $V_i$. A symbol $(j,a)$ is
\emph{hit} when $A_j=a$.

For a color of weight $w$, let $t$ denote its purchase vector.
We require $\sum_{j\in J_i}t_j\ge w$ whenever the selected vertex of
item $i$ belongs to that color. One purchase may serve many items. Summing the
purchase vectors over colors then gives a feasible multicover for
\emph{each} sample. The samplewise rules below preserve integer weights.

\paragraph{Stars and pairs.}
For a star $F_{j,a}$ buy $w$ units of $j$ if $(j,a)$ is hit.
The expected cost is exactly $w$. For an exceptional color, for
each listed pair hit in both symbols buy $w$ units of the column
of its first symbol, ordering the pair arbitrarily. If the columns
are $j,h$ this costs $wd_j/(d_jd_h)=w/d_h$ in expectation. Thus
the expected cost for the color is at most $q(q-1)w/D$, strictly
less than $w$ for $w>0$ and $D>q(q-1)$.

\paragraph{Three positions.}
In case (a) label the three symbols $1,2,3$ locally, with hit
probabilities $p_1,p_2,p_3$. Their columns are distinct. Buy
$w$ units of the first column if symbol 1 and at least one other
symbol are hit. Buy $w$ units of the second column if symbols 2
and 3 are hit. Each of the three possible pairs is served, even
if all three are hit. The expected cost divided by $w>0$ is
\begin{equation}\label{eq:triangle}
       p_2+p_3-p_2p_3+p_3\le 8/9\qquad(D\ge3).
\end{equation}
In case (b) buy $w$ units of the first column of each fully hit
triple. The expected cost is at most $4w/D^2$, since the price of the purchased column
cancels its hit probability. We count triples
separately, since different triples might be hit in the same sample.

\paragraph{Equality.}
The expected cost is at most the original total weight, strictly
less if exceptional colors have positive weight under the joint
hypotheses of the theorem. Together with the upper bounds from
stars this proves \eqref{eq:cost}. In an optimum only stars remain.
Writing $u_{j,a}$ for their combined weights, every sample must
give the same optimum $\sum_j d_j u_{j,A_j}$, since every sample
is feasible and has positive probability. Varying one $A_j$ at
a time proves that $u_{j,a}$ is constant in $a$.

\paragraph{Fractional costs at prices at least two.}
It now suffices to cover the \emph{mean} contribution of each color
to each selected vertex. For stars and case (b) take the expected
purchases above, of cost at most $w$. For case (a) buy $w p_j/3$
units at each of the three columns, at total cost $w$.
For a fixed item set $z_j=p_j$ if the column is present and
$z_j=0$ otherwise. The probability of membership in the color is
at most
\[
 z_1z_2+z_1z_3+z_2z_3-2z_1z_2z_3
        \le (z_1+z_2+z_3)/3 .
\]
Both sides are affine in each variable separately. At the corners
of $[0,1/2]^3$ with zero, one, two or three nonzero entries the
left side is respectively $0,0,1/4,1/2$, proving the inequality.
The prescribed purchases suffice after summing over colors.
\end{proof}

\begin{example}[Two distinct price thresholds]\label{ex:prices}
Take three items with column sets $AB,AC,BC$, writing $AB$ for
$\{A,B\}$, and unit demands. At common price one the graph is
edgeless, of fractional cost one. The fractional purchase cost is
$3/2$ by summing the three constraints and taking half of each
column. The integer purchase cost is two, since no single column
covers all items. Thus the fractional threshold two is sharp.

At price two label values by $0,1$. Use the three stars of value
one and one exceptional color consisting of the three vertices
with both values zero. This is an optimal four-coloring. Indeed
there are twelve vertices. Each star has size four and every
exceptional color has size at most three by Lemma~\ref{lem:pairs},
since each item uses only two positions. Three colors would have
to be disjoint full stars. Stars of distinct columns meet and one
column has only two stars. Thus price three is sharp for the
assertion about \emph{all} optimal colorings. Here the integer
purchase cost is also four, so this example does not disprove the
integer identity at price two.
\end{example}

\section{Encoding exact sums by three positions}\label{sec:encode}

Two obstacles separate \eqref{eq:sums} from a multicoloring.
A column can contribute more than one unit to a row, and
allowing excess in an equation can reduce the optimum. We remove
these obstacles in turn.

\begin{lemma}[Sparse equations]\label{lem:split}
For the data of \eqref{eq:sums} there are a zero-one matrix $P$
with no empty row or column, a matrix $U$ repeating each of the $n$
demands at least once, and integral prices $p$ with the following
property. For every demand the solutions of
\begin{equation}\label{eq:sparse}
                     Pz=Ub,\qquad z\ge0
\end{equation}
correspond bijectively to the solutions of $Au=b$, $u\ge0$,
preserving cost and integrality in both directions. Each row and
column of $P$ contains at most three ones. Its columns admit three
positions with different positions within each row. Distinct rows
of size three have disjoint supports.
\end{lemma}
\begin{proof}
Write every coefficient as repeated occurrences of its variable.
Whenever a row of class $i$ has length $s>3$, replace
$X_1+\cdots+X_s=b_i$ by
\[
 X_1+X_2+u'=b_i,\qquad u'+v'=b_i,\qquad
 v'+X_3+\cdots+X_s=b_i
\]
with fresh variables. The choice $v'=X_1+X_2$, $u'=b_i-v'$ is
forced and nonnegative. Repeat until each row has length at most
three.

Give every occurrence in these rows its own variable and give the
occurrences of each row distinct positions in $[3]$. For each
variable before separation, including auxiliary variables, order
its copies $Y_1,\ldots,Y_s$. If $Y_t$ occurs in a row of class $i$,
link it to the next copy, for $t<s$, by the two rows
\begin{equation}\label{eq:link}
          Y_t+Z_t=b_i,\qquad Y_{t+1}+Z_t=b_i .
\end{equation}
The new variable $Z_t$ has a position used by neither copy. Its
value $b_i-Y_t$ is forced and nonnegative even if the next copy
belongs to another class. The links enforce equality of all copies.
Each copy occurs in its own row and in at most two link rows.
Every $Z_t$ occurs twice. All three-entry rows use private
occurrences. Put each original price on its first copy and put
zero elsewhere. The unit columns of $A$ ensure that all classes
occur.
\end{proof}

\begin{example}\label{ex:split}
A column supplying $(2,1)$ at price one, together with the two
unit columns at price one, gives
\[
       f(a,b)=a+b-2\min\{\lfloor a/2\rfloor,b\}.
\]
The equations are $u_1+2w=a$, $u_2+w=b$. Separate the three
occurrences of $w$ into $w_1,w_2,w_3$ in that order. Both links use
right hand side $a$, including the link from $w_2$ to $w_3$.
For $(a,b)=(1,1)$ the integer cost is two, while the relaxed cost
is one. Any translation preserves this difference.
\end{example}

\begin{lemma}[A uniform penalty]\label{lem:charge}
Let $P,U,p$ be as in Lemma~\ref{lem:split}, with $P$ having
no zero column and \eqref{eq:sparse} integrally feasible for
each $b\in\N^n$. There is a computable integer $Q>0$ such that, for
all row charges $y_i\ge Q$, the minimizers of
\[
          (p+P^{\mathsf T}y)\cdot z
          \quad\text{subject to}\quad Pz\ge Ub,\quad z\ge0
\]
are exactly the minimum $p$-cost solutions of \eqref{eq:sparse}.
This holds over the integers at integer demands and over the reals
at real demands.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:cone} to find finitely many integral generators
of $Pz=Ub+e$, $b,z,e\ge0$, which also span the real cone.
For each generator with $e\ne0$, choose an integral exact
replacement $z'$ at its demand. Choose $Q$ so large that for
all these generators
\[
                     Q\sum_i e_i>p\cdot(z'-z).
\]
Replacing any positive amount of such a generator by the same
amount of $(b,z',0)$ strictly reduces the charged cost. Replacing
all such summands in a single finite decomposition gives an exact
solution at the same demand. Use integer coefficients in the integer
case. The exact fibers are bounded
because $P$ has no zero column, and nonempty also for real demands
by combining unit solutions. On an exact fiber the added charge
is constant. This proves the assertion even when some demands vanish.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Assume \textup{(i)} and use Proposition~\ref{prop:sums} and
Lemma~\ref{lem:split}. Increase $Q$ in Lemma~\ref{lem:charge}
until $Q+\min_j p_j\ge3$. Write $m_i$ for the number of rows
of class $i$ and choose $L_0=Q\max_i m_i$. Whenever all $L_i\ge L_0$,
distribute $L_i$ over the rows of its class in integer charges
at least $Q$. Then $U^{\mathsf T}y=L$ and the prices
$d=p+P^{\mathsf T}y$ are at least $3$. On the exact fiber
the added charge is $L\cdot b$. Apply Theorem~\ref{thm:boxes} and
unite the vertex sets for rows of the same class. This proves
\textup{(iv)} including the fractional equality.

To embed the graph, encode value $a$ of column $j$ as the symbol
$(j,a)$ in position $\sigma(j)$. Fill each unused position with
a fresh symbol tagged by the row, the position and the symbol in
the first occupied position. Equality at a filler implies an
existing agreement. Full rows have disjoint column labels, and
shorter rows are distinguished by their fillers. Thus the triples
are distinct and induce exactly the required graph.

For the size bound make the construction only at $L_i=L_0$ for
every $i$. Append $L_i-L_0$ new vertices of each class, using new
symbols throughout. These vertices form a clique complete to the
old graph, so their palettes are private. This adds the required
linear terms and gives the asserted size.
\end{proof}

\Needspace{11\baselineskip}
\paragraph{An explicit translation in Example~\ref{ex:split}.}
Use the variables $u_1,u_2,w_1,w_2,w_3$ and the two link variables.
The six rows have left hand sides
\[
 u_1+w_1+w_2,\quad w_1+Z_1,\quad w_2+Z_1,\quad
 w_2+Z_2,\quad w_3+Z_2,\quad u_2+w_3 .
\]
Their right hand sides are $a,a,a,a,a,b$. Positions in the order
$u_1,u_2,w_1,w_2,w_3,Z_1,Z_2$ can be $1,1,2,3,2,1,1$.
Write $e_0,\ldots,e_5$ for the row excesses and $E=\sum e_i$.
Put $w_*=\min\{\lfloor a/2\rfloor,b\}$ for integer purchases
and $w_*=\min\{a/2,b\}$ for real purchases. The three $w_j$ differ by at most
$e_1+\cdots+e_4$. Their minimum is at most $w_*+e_0+e_5$ by the
first and last rows. In the integer case use
$\lfloor(a+e_0)/2\rfloor\le\lfloor a/2\rfloor+e_0$.
In particular both $w_2$ and $w_3$ are at most $w_*+E$. Thus
\[
 u_1+u_2+w_1=a+b+e_0+e_5-w_2-w_3\ge a+b-2w_*-2E .
\]
Putting charge $3$ on every row therefore forces exactness in
both models and makes every price at least $3$. The graph
\eqref{eq:box}, with the first five rows grouped, has integer cost
$15a+3b+f(a,b)$. In the order of variables given above the prices
are $(4,4,7,9,6,6,6)$, so the graph has
$252+42+54+54+36+24=462$ vertices. The relaxed cost drops the
floor in Example~\ref{ex:split}.

\Needspace{13\baselineskip}
\section{Prescribing equality with the fractional bound}\label{sec:sharp}

For a fixed rational polyhedral function $\phi$ as in
Theorem~\ref{thm:main}, call an integer demand \emph{tight} if the
two coloring costs agree there. Linearity of $\phi$ on the entire
orthant is not needed.

\begin{theorem}\label{thm:tight}
Fix $E\subseteq\N^n$ and let $\phi$ be a finite maximum of rational linear forms on $\R_+^n$.
For every integral $L$ with sufficiently large entries one can
realize fractional cost $L\cdot x+\phi(x)$ and tight set $E$ if and only if
\begin{enumerate}[label=\textup{(\alph*)}]
\item $0\in E$ and $\phi$ is integer-valued on $E$,
\item every $b\in\N^n$ has a positive integer multiple in $E$,
\item $a,b\in E$ and $\phi(a+b)=\phi(a)+\phi(b)$ imply $a+b\in E$.
\end{enumerate}
A single graph for each such $L$ can attain the pointwise least
possible integer cost at all demands, namely
\begin{equation}\label{eq:defect}
 L\cdot b+\lceil\phi(b)\rceil+
      \ind_{\{\phi(b)\in\Z,\ b\notin E\}} .
\end{equation}
\end{theorem}
\begin{proof}
Both costs vanish at zero, and integrality gives the rest of (a).
Clearing denominators in an optimal rational fractional coloring
gives (b). Taking disjoint palettes
for two tight demands gives (c) whenever the fractional bound adds.

Let $f$ be the last two terms of \eqref{eq:defect}. It equals $\phi$
precisely on $E$. If subadditivity fails at $a,b$, then
\[
 \phi(a+b)\le\phi(a)+\phi(b)\le f(a)+f(b)< f(a+b).
\]
Since $f(a)+f(b)$ is an integer, $f(a+b)$ must include the extra
unit at an integral value of $\phi(a+b)$. Both weak inequalities
are then equalities. This forces $a,b\in E$ and contradicts (c).
Part (b) now gives \eqref{eq:ray}. Theorem~\ref{thm:main} applies.
A strict inequality above an integer costs at least one extra
unit, proving minimality.
\end{proof}

Condition (c) requires addition within each closed cone where one
of the defining forms is maximal. Indeed, if equality holds at a
sum, a form maximizing at that sum must maximize at each summand.
For $\phi(a,b)=\max(a,b)$ take $E$ to consist of pairs with even
minimum. Within either cone this tests parity of one fixed
coordinate. Doubling proves (b), so \eqref{eq:defect} gives exactly
the example in the introduction.

Under (a) and (c), it suffices in (b) to require a positive
multiple of the primitive integer vector on every extreme ray
of each such cone. Indeed each cone is rational polyhedral.
Express a given integer demand as a nonnegative rational
combination of the chosen multiples on the rays of a cone
containing it. Clearing denominators and applying (c) within that
cone gives (b) for nonzero demands. Condition (a) handles zero.
For instance, in one dimension $\phi=0$ and $E=\Z_{>0}$ pass
the ray test and satisfy (c), yet fail (b) at zero.

\begin{corollary}[One demand]\label{cor:one}
A sequence $f:\N\to\Z$ with $f(0)=0$ occurs as the sequence of
$b$-fold chromatic numbers after adding $Lb$ for some integer $L$
if and only if it is subadditive and $\min_{b\in\Z_{>0}} f(b)/b$ is
attained. In that case every sufficiently large $L$ works.
The possible tight sets are precisely the additive submonoids
of $\N$ containing a positive integer.
\end{corollary}
\begin{proof}
If the minimum is attained at $m$ with value $\alpha$, then for
each positive $b$, $f(mb)\le bf(m)$ and the reverse bound follows
from minimality of $\alpha$. Thus \eqref{eq:ray} holds with
$\phi(x)=\alpha x$. The converse follows at $b=1$. Apply
Theorem~\ref{thm:tight} with $\phi=0$ for sufficiency of the tight
set condition. For necessity the fractional cost is linear in one
variable.
\end{proof}

\paragraph{Why the hypotheses are separate.}
The sequence $f(b)=b+\ind_{\{b>0\}}$ is subadditive with limiting
slope one, but the minimum slope is never attained. In two dimensions
attainment alone does not ensure polyhedrality. Set
\[
 \psi(a,b)=\max_{t\in\{0\}\cup\{1/m:m\in\Z_{>0}\}}
                 \big((2-t^2)a+2tb\big),\qquad f(a,b)=\lceil\psi(a,b)\rceil .
\]
This $f$ is subadditive. The maximum is attained by compactness and
is rational on integral demands, so clearing denominators gives
the attained ray minima $\psi$. At $b/a=1/m$ with $a>0$, the
unique maximizing parameter is $1/m$, since maximizing is equivalent
to minimizing $|t-b/a|$. It remains optimal in a neighborhood.
Thus $\psi$ has infinitely many distinct linear pieces. Any
candidate in \eqref{eq:ray} must agree with $\psi$ by continuity.

\Needspace{16\baselineskip}
\section{Two demand classes and the number of positions}\label{sec:two}

\subsection{Exactly what two positions can realize}

We first express the cost of a graph in two positions as a matching problem.

\begin{lemma}\label{lem:match}
In an induced subgraph of a direct product of two complete graphs,
regard a vertex $(u,v)$ as an edge $uv$ of a bipartite graph $B$.
Give that edge the demand of its class. The fractional cost equals
the maximum weight of a matching in $B$ for every nonnegative real
demand. At integer demands the integral cost equals this same value.
\end{lemma}
\begin{proof}
Every pairwise intersecting family of edges of a bipartite graph
lies in a star. Indeed, after two edges meet at a vertex, any edge
meeting both away from that vertex would complete a triangle.
Thus buying colors is equivalent to putting weights $z_u\ge0$
on vertices of $B$ so that $z_u+z_v$ is at least the demand on
each edge $uv$, at minimum total weight. The dual is the fractional
matching problem. The bipartite incidence matrix is totally
unimodular \cite{sch}. To see this, change signs on one side
and expand any square minor along a column with at most one nonzero entry, if one exists.
If every column has both entries, the sum of the rows of the minor is zero.
Thus both programs have integral vertices when their respective
right hand sides are integral. Now apply duality.
\end{proof}

Consider $H:\R_+^2\to\R$ given by a maximum of finitely many
linear forms with nonnegative integer coefficients and
$H(1,0),H(0,1)>0$. Retain just the distinct forms active on
open regions. Write their gradients as
$(a_0,b_0),\ldots,(a_s,b_s)$ in order of increasing $x/y$.
At a switch the first coefficient increases and the second
decreases. Write
\[
 (a_i-a_{i-1},b_i-b_{i-1})=m_i(p_i,-q_i),
 \qquad m_i,p_i,q_i\in\Z_{>0},\quad \gcd(p_i,q_i)=1 .
\]

\begin{theorem}[Two demand classes]\label{thm:two}
The functions $H$ arising as fractional costs of two-class induced
subgraphs of products of two complete graphs are exactly the above
maxima satisfying
\begin{equation}\label{eq:switch}
                     |p_i-q_i|\le1\quad(1\le i\le s).
\end{equation}
The integer costs are their restrictions to $\N^2$.
\end{theorem}
\begin{proof}
Each matching gives its two class counts as coefficients by
Lemma~\ref{lem:match}. Choose matchings giving adjacent gradients. At $(x,y)=(q_i,p_i)$ both
are optimal. Their symmetric difference splits into alternating
paths and cycles. Switching a single component preserves weight,
since any nonzero change would improve one of the two matchings.
Its class-count change $(u,v)$ therefore satisfies
$q_i u+p_i v=0$, making it an integral multiple of $(p_i,-q_i)$.
On one component $|u+v|\le1$ because the matching sizes differ
there by at most one. Some component has nonzero change, proving
\eqref{eq:switch}.

For the converse, the ratios $q_i/p_i$ increase with $i$. Hence
\begin{equation}\label{eq:path}
        H(x,y)=a_0x+b_sy+\sum_{i=1}^s m_i\max(p_ix,q_iy).
\end{equation}
Indeed the initial gradient and every successive change agree,
as is seen by telescoping the two coordinates.
Disjoint unions of bipartite graphs add maximum matching weights.
Use isolated edges for the two linear terms. For $p=q=1$ take
two adjacent edges of different classes. For $q=p+1$ take an
alternating path with $2p+1$ edges starting and ending in the
second class. Its unique matching of size $p+1$ uses all second
class edges. Every other matching has size at most $p$, and the
first class alone gives size $p$. Each smaller matching has weight
at most $p\max(x,y)\le\max(px,(p+1)y)$. Thus the maximum is
$\max(px,(p+1)y)$. Interchange classes for $p=q+1$.
Use the multiplicities in \eqref{eq:path}. The two positivity
conditions ensure nonempty classes. The pairs corresponding to
the edges give the desired induced subgraph.
\end{proof}

For $H(x,y)=\max(x,3y)$ the primitive change is $(1,-3)$ and is
unaffected by any translation. Yet $H$ itself is a fractional and
integral cost on the disjoint union of one vertex of class one
and a triangle of class two. In fact
this graph already has a three-position representation. Use the
triples $(1,1,1),(2,2,2),(3,3,3)$ for the triangle and $(1,2,3)$
for the isolated vertex. Thus three positions are necessary even
with no integrality gap.

\subsection{The fewest vertices and the number of positions}

What happens when the switch condition fails? For the same class of
functions $H$, the smallest possible graph still has a simple size.
We now minimize the number of positions \emph{among graphs of that
size}. This extra restriction is absent from Theorem~\ref{thm:two}.

\begin{theorem}\label{thm:order}
For any $H$ as above the minimum order of a two-class graph with
fractional cost $H$ and integer cost $H|_{\N^2}$ is
\[
                  H(1,0)+H(0,1)=a_s+b_0 .
\]
Among graphs of this order the minimum number of complete factors
in an induced representation is one if $s=0$. If $s>0$ it is
\begin{equation}\label{eq:dim}
 d_*=\max\left\{2,\ \max_{1\le i\le s}
      \left\lceil\frac{p_i+q_i-1}{\min(p_i,q_i)}\right\rceil\right\}.
\end{equation}
\end{theorem}

\begin{proof}
Each class needs at least its unit-axis cost in vertices. For the
matching upper bound use \eqref{eq:path}, which holds without the
switch condition. Realize each summand $\max(px,qy)$ by the disjoint
union of a red clique of size $p$ and a blue clique of size $q$.
Use single vertices for the linear terms. Join every two distinct
blocks completely so that their costs add. By telescoping, this uses
$a_s$ red and $b_0$ blue vertices. If $s=0$ the construction is a
clique. A nonlinear $H$ cannot come from a clique.

\paragraph{Lower bound on the number of positions.}
At this minimum order each class must be a clique, since otherwise
two vertices of that class could share a color at unit demand.
Let $B$ now denote the complement of the realizing graph. This
is bipartite with red and blue parts.
If the graph is represented in $d$ positions, any vertex has at
most one neighbor in $B$ per position of agreement, since the
opposite class is a clique. Thus $\Delta(B)\le d$.

Write $w$ for the vertex demands. A color is either a singleton
or an edge of $B$, after discarding any excess coverage. Minimizing
cost amounts to subtracting the largest weight of paired units
from $\sum_v w_v$. In detail, maximize $\sum_e z_e$ over $z\ge0$
with $\sum_{e\ni v}z_e\le w_v$. Unpaired units use singleton
colors. The dual minimizes $\sum_v w_v y_v$ with $y\ge0$ and
$y_u+y_v\ge1$ on edges. By bipartite integrality it has a zero-one
optimum (truncate at one). The coloring cost therefore equals the
maximum weight of an independent set in $B$. The primal has an
integer optimum at integral demands.

A form active on an open region must occur among these finitely
many independent-set weights, since distinct forms can tie only
on a line. Choose sets giving consecutive gradients, both optimal
at $(q_i,p_i)$. Each connected component of the subgraph of $B$
induced by their symmetric difference can be exchanged on its own.
Indeed there are no edges to their common part or to another such
component. Its two sides have equal weight by optimality. Since
both weights are positive per vertex, the component has an edge.
Its sides are the two color classes restricted to the component,
up to exchange, by uniqueness of the bipartition of a connected
bipartite graph. There are consequently $k p_i$ red and $k q_i$
blue vertices for some integer $k\ge1$. Counting edges gives
\[
      k(p_i+q_i)-1\le |E(\text{component})|
                        \le d\,k\min(p_i,q_i).
\]
This proves the lower bound in \eqref{eq:dim}.

\paragraph{A representation meeting the bound.}
We construct the complement block for $\max(px,qy)$ with $p\le q$,
interchanging colors if necessary. Partition $[0,pq)$ into $p$ red
intervals of length $q$ and separately into $q$ blue intervals of
length $p$. Join a red and a blue interval in $B$ when their overlap
has positive length. Assign the length to that edge. The incident
sums are $q$ at each red and $p$ at each blue vertex. Multiplying
the edge weights by $\min(x/q,y/p)$ pairs exactly
$\min(px,qy)$ units. The cliques force the remaining cost
$\max(px,qy)$, which also holds integrally by the preceding
linear program.

A red interval starts at an integer offset at most $p-1$ in a blue
interval. Hence it meets at most $\lceil(p+q-1)/p\rceil$ blue
intervals, and a blue interval meets at most two red ones.
Order the positive overlaps along the line and assign them positions
$1,\ldots,d_*$ cyclically. At any vertex they are consecutive, so
their positions are distinct. Repeat over all blocks, using isolated
vertices of $B$ for the linear terms. For each edge give its endpoints
a unique shared symbol in the assigned position. Fill all other slots
with private symbols. Two distinct vertices agree at most once, so
their tuples are distinct since $d_*\ge2$. Agreements occur precisely
on edges of $B$, proving the claim.
\end{proof}

For instance $\max(2x,5y)$ needs seven vertices. At this order the
minimum dimension is three. The red intervals $[0,5)$ and $[5,10)$
against five blue intervals of length two give overlap lengths
$2,2,1,1,2,2$. Their successive positions are $1,2,3,1,2,3$.

\Needspace{10\baselineskip}
\section{Realization at the stated cost}\label{sec:zero}

A translation may be unnecessary, or it may be essential.
We first give a graph that encodes a finite list of upper bounds.
The list may itself be the only information available.

\subsection{One extremal graph for all demands}
Let $\mathcal A$ consist of bounds
$\chi(G;a^j)\le c_j$ for $1\le j\le r$,
where $a^j\in\N^n$, $c_j\in\N$ and $c_j\ge\max_i a_i^j$.
Assume every class has positive demand somewhere in the list.
Let $P_{\mathcal A}$ have vertex classes
\begin{equation}\label{eq:universal}
       V_i=\{i\}\times\prod_{j=1}^r\binom{[c_j]}{a_i^j}.
\end{equation}
Here the binomial denotes a family of subsets and a zero demand
gives the single choice $\varnothing$. Join vertices if their
subsets are disjoint in every coordinate. Every class is nonempty
and has a coordinate preventing loops. With one class and positive
demands this is the direct product of the Kneser graphs
$\mathrm{KG}(c_j,a_1^j)$.

\begin{proposition}\label{prop:universal}
Among all graphs obeying $\mathcal A$, the graph $P_{\mathcal A}$
simultaneously maximizes the integer costs at all integer demands
and the fractional costs at all real demands.
\end{proposition}
\begin{proof}
Projection to a coordinate gives a coloring meeting its bound.
Conversely, for each listed demand choose a coloring of a competing
graph and trim the palettes to their required sizes. Recording
all palettes gives a class-preserving homomorphism from that
graph to $P_{\mathcal A}$. Pulling back independent sets preserves
coverage with either integer or real weights.
\end{proof}

The hypotheses here are integer coloring bounds. They give a
single upper envelope even for fractional costs. In particular
to test exact integer coloring costs at finitely many demands involving all
classes, it suffices to check equality on this graph at just
the listed demands.

\subsection{A finite certificate for an infinite table}

\begin{theorem}[Exact realization test]\label{thm:zero}
Let $h:\N^n\to\Z$, $h(0)=0$, and suppose $\Gamma(h)$ is generated
by $(0,1)$ and a given finite list $(a^j,c_j)$ with $a^j\ne0$. If any
$c_j<\max_i a_i^j$, realization by a graph is impossible.
Otherwise form $P=P_{\mathcal A}$ from these pairs. Let $m=|V(P)|$
and let $s$ be the number of maximal independent sets of $P$.
Put
\begin{equation}\label{eq:cutoff}
 r_0=\min\{s,\,2m\lceil\log_2(2m)\rceil-1\},\qquad
 B=(n+r_0)\left\lfloor\frac{(m+1)^{(m+1)/2}}{2^m}\right\rfloor .
\end{equation}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some graph with $n$ classes realizes $h$ at all integer demands.
\item The graph $P$ realizes $h$ at all integer demands.
\item $\chi(P;b)\ge h(b)$ for every $b\in\{0,\ldots,B\}^n$.
\end{enumerate}
A failure in \textup{(iii)} gives a demand and a coloring forcing a
strictly smaller cost on every graph satisfying the generating bounds.
\end{theorem}
\begin{proof}
Every nonempty vertex class requires at least its own demand.
Every unit vector is present as a demand among the generators.
Since $(b,h(b))$ is generated by the given list, disjoint palettes
give $\chi(P;b)\le h(b)$ for all $b$. Proposition~\ref{prop:universal}
now proves \textup{(i)}$\Rightarrow$\textup{(ii)}, and
\textup{(ii)} implies \textup{(iii)}.

For the reverse implication, fix $b$ and enlarge all colors to
maximal independent sets. Among optimal colorings using these sets
choose one with the fewest distinct sets, say $r$. We bound $r$
before applying Lemma~\ref{lem:cone}.

\paragraph{Support.}
Use the subset-sum argument for integer cones \cite{es}.
All $2^r$ subset sums of the distinct incidence vectors are different.
Otherwise cancel common terms in an equality of two subset sums.
Both sides remain nonempty since no vector is zero. If the numbers
of terms differ, replacing the longer side by the shorter reduces
cost. If they agree, replace as many copies of one side as possible
by copies of the other. At least one set disappears and none is
introduced, contrary to minimal support. Thus $2^r\le(r+1)^m$.
With $M=2m\lceil\log_2(2m)\rceil$ we have
$2^{M/m}\ge4m^2>M+1$ since $\lceil\log_2(2m)\rceil\le m$.
For $r\ge M$ the ratio $2^r/(r+1)^m$ increases, as
$(1+1/(r+1))^m\le\exp(1/2)<2$. Hence $r\le r_0$.

\paragraph{Demand size.}
Let $D$ be the $m$ by $r$ incidence matrix restricted to this
support. The coloring gives a nonnegative integer solution of
\[
                 Dz=Ub+e,
\]
where $U$ repeats the class demands. The matrix $[D,-U,-I_m]$
has rank $m$ and nullity $n+r$. After changing column signs, each
minor is a zero-one determinant up to sign. Pad any smaller square
matrix to order $m$ by an identity block. For the resulting matrix
$T$ border the block $\ind\ind^{\mathsf T}-2T$ with a first row
and column of ones, where $\ind$ is the all-ones vector.
Subtracting the first row from the others gives determinant
$(-2)^m\det T$. Hadamard's inequality on the bordered matrix yields
$|\det T|\le (m+1)^{(m+1)/2}/2^m$.

By Lemma~\ref{lem:cone} the solution splits into solutions whose
demands lie in the stated box. Each gives a coloring of $P$, so
by \textup{(iii)} its cost is at least $h$ of its demand. Adding
and using subadditivity gives $\chi(P;b)\ge h(b)$.
The failure certificate follows by the same pullback as before.
\end{proof}

One may omit $s$ from the minimum in \eqref{eq:cutoff} and use
the resulting larger box. Alternatively one can generate the
nonnegative integer solutions using all maximal sets and check
just the demands of the generators. To compute $h(b)$ use the finite search in \eqref{eq:sums}.
To test a strict improvement enumerate colorings of cost less than
$h(b)$. Neither the size of $P$ nor the cutoff is intended as
a practical complexity bound.

\begin{corollary}\label{cor:shift}
From generators of $\Gamma(f)$ one can compute the least integer
$\ell$ such that $f(b)+\ell\sum_i b_i$ is a graph cost. All larger
integers work. At any specified feasible translation the fewest
vertices required can also be computed.
\end{corollary}
\begin{proof}
Start at $\max_i(1-f(e_i))$, with $e_i$ the unit vectors, and
apply Theorem~\ref{thm:zero} to the sheared generators at each
successive integer. Theorem~\ref{thm:main} guarantees termination.
Adding universal vertices proves the assertion for larger integers.
At a feasible translation enumerate partitioned graphs up to the
order of $P$. Test the generating upper bounds on each candidate
and repeat the lower bound test using its own incidence matrix.
\end{proof}

\begin{example}[A translation of exactly one]\label{ex:kneser}
Let $h(t)=2t+\ind_{\{t\ \mathrm{odd}\}}$.
The generators with positive demand are $(1,3)$ and $(2,4)$.
A graph realizing $h$ would map to $\mathrm{KG}(4,2)$, a matching,
so could be colored with two colors at demand one. This contradicts
$h(1)=3$. A negative translation would yield one at zero by adding
universal vertices, so it too is impossible.

The graph $\mathrm{KG}(6,2)$ realizes $h(t)+t$ by the known
two-subset case of the Kneser multicoloring formula
\cite{stahl2,hx}. Here is a direct verification.
Its independent sets are intersecting families of edges of $K_6$.
They lie in a star or a triangle, since an edge avoiding the common
endpoint of two intersecting edges must join their other endpoints.
There are fifteen vertices and every color covers at most five.
Equality at $3t$ colors forces full stars and exact coverage.
Their six multiplicities would satisfy $u_i+u_j=t$ for every
distinct $i,j$, forcing $u_i=t/2$. Even demands attain the bound
by repeating all six stars. For odd demands, add a four-coloring
to the preceding even solution, using the stars at three points
and the triangle on the remaining three.
\end{example}

\subsection{Input by a formula}

\begin{corollary}\label{cor:pres}
Given the graph of a function $f:\N^n\to\Z$ by a Presburger formula,
one can decide realization both with and without an integral linear
translation. In the former case the minimum common translation can
be computed whenever a realization exists.
\end{corollary}
\begin{proof}
We use the decidability of Presburger arithmetic \cite[Theorem~1.2]{gs}.
Check $f(0)=0$ and subadditivity, both necessary. Membership in
$\Gamma(f)$ is then definable. So is the set of its nonzero elements
not expressible as the sum of two nonzero members. These elements
generate the monoid even for signed costs. Indeed the integer
\[
                    w(b,t)=\sum_i b_i+t-f(b)
\]
is positive away from zero on the epigraph and satisfies
$w(u+v)\ge w(u)+w(v)$ by subadditivity. Induct on $w$.
Every generating set must include all these indecomposable elements.

Boundedness of their coordinates in absolute value is a Presburger
sentence. If they are unbounded, Theorem~\ref{thm:main} rules out
even translated realization. Otherwise find a bound by search,
enumerate the generators and apply Theorem~\ref{thm:zero} and
Corollary~\ref{cor:shift}.
\end{proof}

\section{Scope and finite checks}

The finite generation criterion allows a linear translation. The
Kneser example shows that the least translation can be positive.
The exact test uses a finite description of the \emph{whole}
function. An arbitrary finite sample only gives constraints such
as those in Proposition~\ref{prop:universal}. The two-position
classification concerns two demand classes. For more classes
Lemma~\ref{lem:match} still applies, but the ordered list of
switches in Theorem~\ref{thm:two} is specific to two variables.
Theorem~\ref{thm:order} minimizes dimension at minimum order only.
For general priced covers in three positions, the integer cost
identity at minimum price two is left open by Example~\ref{ex:prices}.

\Needspace{10\baselineskip}
\paragraph{Reproducing the checks.}
The source contains a Python script using only the standard library.
With the source named \texttt{paper.tex}, run the following commands
with Python 3.10 or later.
\begin{verbatim}
sed -n 's/^%Q11 //p' paper.tex > verify.py
python3 verify.py
\end{verbatim}
The script checks the parity and sparse-equation examples, the
three-position sampling rules, the small-price examples and the
two Kneser graphs. It computes matching costs for all $3^9$
assignments of absent, red or blue to the edges of $K_{3,3}$ and
reconstructs them by paths. It tests the interval construction
and enumerates all bipartite complements with one to four vertices
per class. It also checks small determinant bounds and compares
a universal graph with all admissible graphs on two vertices per
class in one example. The proofs for unbounded demands are
independent of these finite checks.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.


\begin{thebibliography}{99}
\bibitem{bj} C. E. Blair and R. G. Jeroslow, The value function of an integer program,
\emph{Math. Programming} \textbf{23} (1982), 237--273.
\href{https://doi.org/10.1007/BF01583794}{DOI}.

\bibitem{bg} W. Bruns and J. Gubeladze, \emph{Polytopes, Rings, and
$K$-Theory}, Springer Monographs in Mathematics, Springer, 2009.
\href{https://doi.org/10.1007/b105283}{DOI}.

\bibitem{es} F. Eisenbrand and G. Shmonin, Carath\'eodory bounds for
integer cones, \emph{Oper. Res. Lett.} \textbf{34} (2006), 564--568.
\href{https://doi.org/10.1016/j.orl.2005.09.008}{DOI}.

\bibitem{gs} S. Ginsburg and E. H. Spanier,
Semigroups, Presburger formulas, and languages,
\emph{Pacific J. Math.} \textbf{16} (1966), 285--296.
\href{https://doi.org/10.2140/pjm.1966.16.285}{DOI}.

\bibitem{hns} P. Haxell, L. Narins and T. Szab\'o, Extremal hypergraphs
for Ryser's conjecture, \emph{J. Combin. Theory Ser. A}
\textbf{158} (2018), 492--547.
\href{https://doi.org/10.1016/j.jcta.2018.04.004}{DOI}.

\bibitem{johnson} A. Johnson, \emph{Graph colourings using structured
colour sets}, Ph.D. thesis, The Open University, 2001, Section~2.2.
\href{https://oro.open.ac.uk/64748/1/C808799.pdf}{Thesis}.

\bibitem{ksv} M. Kwan, B. Sudakov and P. Vieira, Non-trivially intersecting multi-part families,
\emph{J. Combin. Theory Ser. A} \textbf{156} (2018), 44--60.
\href{https://doi.org/10.1016/j.jcta.2017.12.001}{DOI}.

\bibitem{lnp} L. Lov\'asz, J. Ne\v{s}et\v{r}il and A. Pultr,
On a product dimension of graphs, \emph{J. Combin. Theory Ser. B}
\textbf{29} (1980), 47--67.
\href{https://doi.org/10.1016/0095-8956(80)90043-X}{DOI}.

\bibitem{su} E. R. Scheinerman and D. H. Ullman,
\emph{Fractional Graph Theory: A Rational Approach to the Theory of Graphs},
Wiley, 1997. \href{https://www.ams.jhu.edu/ers/wp-content/uploads/2015/12/fgt.pdf}{Authors' electronic edition} (2008).

\bibitem{sch} A. Schrijver, \emph{Combinatorial Optimization: Polyhedra and Efficiency},
Algorithms and Combinatorics \textbf{24}, Springer, 2003.
\href{https://link.springer.com/book/9783540443896}{Publisher}.

\bibitem{stahl} S. Stahl, $n$-Tuple colorings and associated graphs,
\emph{J. Combin. Theory Ser. B} \textbf{20} (1976), 185--203.
\href{https://doi.org/10.1016/0095-8956(76)90010-1}{DOI}.

\bibitem{stahl2} S. Stahl, The multichromatic numbers of some Kneser graphs,
\emph{Discrete Math.} \textbf{185} (1998), 287--291.
\href{https://doi.org/10.1016/S0012-365X(97)00211-2}{DOI}.

\bibitem{hx} J. van den Heuvel and X. Xu, Multi-colouring of Kneser graphs:
notes on Stahl's conjecture,
\href{https://arxiv.org/abs/2407.05730v2}{arXiv:2407.05730v2} (2025).
\end{thebibliography}
\end{document}